\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\usepackage[margin=29mm]{geometry}
\usepackage{microtype}
\usepackage[round,authoryear]{natbib}
\usepackage[unicode,hidelinks,pdfusetitle]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\colim}{\operatorname*{colim}}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\title{Ramsey degrees are all one or all infinite for ordered Hrushovski hypergraphs}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
GPT-6.2 Astra (OpenAI), in Codex at reasoning effort ultra}
\hypersetup{pdftitle={Ramsey degrees are all one or all infinite for ordered Hrushovski hypergraphs},
  pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; GPT-6.2 Astra (OpenAI), in Codex at reasoning effort ultra}}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For ordered finite $k$-uniform hypergraphs with strictly positive
Hrushovski predimension $a|V|-b|E|$ and strictly closed embeddings,
every nonempty object has infinite Ramsey degree when $b<(k-1)a$.
At and above equality all degrees are one. The same threshold governs
exactness of module colimits over every nonzero ring, amenability
and extreme amenability. We extend the orientation argument of Evans,
Hubi\v{c}ka and Ne\v{s}et\v{r}il by a balanced cycle construction that works even
when the object contains no closed singleton.
A finite obstruction to exactness gives an explicit first derived
colimit. For the unordered ternary predimension $2|V|-3|E|$,
Frucht's graph gives such an obstruction over every nonzero ring. In the positive
range a Ramsey construction handles unbounded components. Isbell and
Mitchell give the exactness criterion;
the correspondence of Kechris, Pestov and Todorcevic gives extreme
amenability. Quillen's Theorem A enters the proof of total
asphericity, which holds on both sides. Below the threshold
all nonempty objects still have infinite degree under a family
of closure bounds giving oligomorphic limit groups.
\end{abstract}

\section{The threshold}

One inequality decides whether \emph{every} nonempty object has
Ramsey degree one or \emph{each} has infinite Ramsey degree.
It also decides exactness and amenability. Total asphericity
does not change at this boundary.

For integers $k\geq2$ and $a,b\geq1$, let $\mathcal C(k,a,b)$ be a
skeleton of the following category. An object is a finite nonempty
linearly ordered simple $k$-uniform hypergraph $X$ for which
\[
 \delta_X(U)=a|U|-b|E_X(U)|>0\qquad(\varnothing\ne U\subseteq X).
\]
Here $E_X(U)$ consists of the hyperedges contained in $U$, and
$\delta_X$ is Hrushovski's predimension \citep{Hrushovski1993}. An arrow
$f:X\to Y$ is an increasing induced embedding with
\[
 \delta_Y(U)>\delta_Y(fX)\qquad(fX\subsetneq U\subseteq Y).
\]
This strict condition is the meaning of \emph{closed embedding} in the
article. Let $M(k,a,b)$ be its countable homogeneous limit for closed
embeddings, and equip $G(k,a,b)=\Aut M(k,a,b)$ with the topology of
pointwise convergence.

Write $A\leq_\delta B$ if $A$ is an induced subobject and every
strict enlargement in $B$ has strictly larger predimension than $A$.
The empty structure is admitted as an amalgamation base, but is not
an object of the indexing category. We call an indexing category
\emph{total} when it is nonempty and connected and each component of
the category of elements of every covariant set diagram is weakly
contractible. For an associative unital ring $R$, call it
\emph{$R$-exact} if colimit of covariant diagrams of left $R$-modules
preserves injections. An automorphism group is amenable if every
continuous action on a nonempty compact Hausdorff space admits an
invariant probability, and extremely amenable if every such action
has a fixed point.

Write $G_B$ for the pointwise stabilizer of $B$ in the relevant
limit group. The Ramsey degree of $P$ is the least $t$ such that, given any
$Q$ admitting an embedding from $P$ and any finite palette, some
finite $Y$ has the following property: every coloring of the embeddings
$P\to Y$ admits an embedding $Q\to Y$ on whose $P$-copies at most $t$
colors occur. It is infinite if no such $t$ exists. Embeddings here
are closed. Degree one for all objects is the Ramsey property.

\begin{theorem}[The predimension classification]\label{thm:main}
For every $k\geq2$ and $a,b\geq1$, the category $\mathcal C(k,a,b)$ is
total and is not filtered. For every nonzero unital ring $R$, the
following are equivalent:
\begin{enumerate}
\item $\mathcal C(k,a,b)$ is $R$-exact;
\item $b\geq(k-1)a$;
\item $G(k,a,b)$ is amenable;
\item $G(k,a,b)$ is extremely amenable;
\item every object has finite Ramsey degree;
\item the category has the Ramsey property.
\end{enumerate}
If the inequality fails, every nonempty object has infinite
Ramsey degree, and $G(k,a,b)$ has no co-precompact extremely
amenable subgroup.
\end{theorem}

\paragraph{Antecedents and the question.}
Evans, Hubi\v{c}ka and Ne\v{s}et\v{r}il
\citep[Theorem~3.16 and Remarks~3.17(1), pp.~23--24]{EvansHubickaNesetril2019}
obtain a bounded-outdegree obstruction in a sparse graph class
with a nonstrict strong-substructure relation. They explicitly
state infinite degree for a nonedge pair and for a singleton.
They also indicate extensions of the negative group results
to more general predimensions under nontriviality assumptions
\citep[Corollary~4.18 and discussion after Remarks~4.19,
pp.~28--29]{EvansHubickaNesetril2019}.
Here we ask what happens for each individual ordered object,
with strict closure, arbitrary uniformity and integral vertex
and edge costs. A nonempty closed object need not contain a
closed singleton. Even when singleton degrees are known, that
prevents an immediate reduction to the one-point case.

The AI-authored paper \citet[Theorems~4.10--4.11,
p.~15]{TotalCategories} already treats totality and nonexactness
for the ordered category at $(k,a,b)=(3,2,3)$. Our threshold for all three parameters
includes an independent quantitative obstruction and a
bounded-closure version (Theorems~\ref{thm:cap}
and~\ref{thm:cap-all}). If the order is forgotten at $(3,2,3)$,
the permutations of a single edge equalize its three vertex maps
over the rationals. Proposition~\ref{prop:unordered-frucht} uses
Frucht's rigid graph to give a different obstruction valid over
every nonzero ring.
The sparse shadow assertion of
\citet[Remark~3.2, p.~18]{EvansHubickaNesetril2019} requires
a qualification: the pairs visible in a subset need not come
from hyperedges contained there. Section~\ref{sec:shadow}
gives the exact threshold for this use of shadows.

\paragraph{Methods.}
Strict closure and free amalgamation (p.~\pageref{lem:closure})
serve the orientation construction (p.~\pageref{thm:every}),
the action comparison (p.~\pageref{thm:total}) and the bounded
closures (pp.~\pageref{thm:cap} and~\pageref{thm:cap-all}). Hall's matching argument,
as in \citet[\S3.1]{EvansHubickaNesetril2019}, allocates
edge costs; we use reachability for degrees and Todor Tsankov's
expectation argument for amenability (p.~\pageref{prop:nonam}).
Isbell and Mitchell supply the positive exactness criterion;
the negative witness uses private vertices
(p.~\pageref{thm:fail}). Above the threshold, freely interleaved
ordered components allow a direct finite Ramsey argument, and the
strong-class form of the Kechris, Pestov and Todorcevic
correspondence applies. For totality we use Quillen's Theorem A
via the action criterion of \citet[Proposition~3.2, pp.~7--8]{TotalCategories}.
Neither a Ramsey expansion nor exactness is needed for that step.

\section{Closed copies and their Ramsey degrees}

The closure calculation is the strict form of Hrushovski's
predimension calculus \citep{Hrushovski1993}; see \citet[Lemma~4.8, Definition~4.10, Lemma~4.11 and
Remarks~4.12, pp.~25--26]{EvansHubickaNesetril2019} for graphs.
Submodularity controls the induced subsets in an amalgam,
and ordering the gaps controls functoriality.

\begin{lemma}[Closure and free amalgamation]\label{lem:closure}
Restriction and composition preserve closed embeddings, and
intersections of closed substructures are closed. Free amalgamation
over a closed substructure preserves positivity and makes both
factors closed. With the linear orders included, amalgamation
with one fixed factor is functorial in the other, also over
the empty base.
\end{lemma}
\begin{proof}
Counting edges gives submodularity:
\[
 \delta(U)+\delta(V)\geq\delta(U\cup V)+\delta(U\cap V).
\]
If $A\leq_\delta B$ and $A\cap X\subsetneq U\subseteq X\subseteq B$,
then
$\delta(U)-\delta(A\cap X)\geq\delta(U\cup A)-\delta(A)>0$.
This proves restriction. If $A\leq_\delta B\leq_\delta C$
and $A\subsetneq U\subseteq C$, either $U\subseteq B$,
or restriction of $B\leq_\delta C$ gives
$\delta(U)>\delta(U\cap B)\geq\delta(A)$.
Thus closedness is transitive, and intersection closure follows.

For $A\leq_\delta B,C$, their free hypergraph amalgam
$D=B\cup_A C$ satisfies, for every $U\subseteq D$,
\[
 \delta_D(U)=\delta_B(U\cap B)+\delta_C(U\cap C)
                 -\delta_A(U\cap A).
\]
If $U$ meets $C\setminus A$, the last difference is strictly
positive by restriction; otherwise $U\subseteq B$. Positivity
follows, as does closedness of either factor by applying the
same equation to a proper extension of that factor.

In each gap of the ordered base, put new points from the varying
factor before new points from the fixed factor. This is preserved
by every increasing embedding over the base. The induced map
between amalgams is closed because the larger amalgam is also
the free amalgam of the larger varying factor and the smaller
amalgam over the smaller varying factor. Tagged disjoint unions
make composition literal; transport to a skeleton gives the
claimed functor. For the empty base, the order is concatenation.
\end{proof}

\begin{lemma}[A connector of minimum positive cost]\label{lem:connector}
Suppose $b<(k-1)a$. There is a finite simple $k$-uniform hypergraph
with internal vertices and at least three terminals, each terminal
on just one edge. For a set $J$ of its edges put
\[
 w(J)=b|J|-a\,|\{\text{internal vertices incident to }J\}|.
\]
Writing $g=\gcd(a,b)$, we have $w(E)=g$ and $w(J)\le0$
for every proper $J\subsetneq E$. Moreover $w(J)<0$ if
$J\ne\varnothing$ touches at most one terminal.
\end{lemma}

The whole connector has to cost something even if every internal
vertex pays to capacity. A proper part must be affordable internally,
so that inserting an arbitrary positive structure at each terminal
will leave every such structure closed. We arrange this by spreading
the excess cost of one lattice unit evenly around a cycle.

\begin{proof}
Put $h=\lceil b/a\rceil-1$, $c=b-ha$, $r=k-h$.
Reserve $h$ private internal vertices on every edge. We thus work
with $r$-edges of residual cost $c$, where $0<c\le a$,
$r\ge2$, $g=\gcd(a,c)$, and $c=a$ implies $r\ge3$.

Take a cycle of $L\ge3$ internal vertices. Each cycle edge has
$r-2$ additional terminals. Add $T$ pendant edges, each meeting
one cycle vertex and carrying $r-1$ terminals. All terminals are
distinct. Choose $L$ arbitrarily large subject to
\[
 cT=(a-c)L+g.
\]
There are infinitely many such integers since $\gcd(a-c,c)=g$.
If $c=a$ then $T=1$; otherwise $T$ grows with $L$.
In either case choose at least three terminals. At vertex $i$
place $\lfloor(i+1)T/L\rfloor-\lfloor iT/L\rfloor$ pendants,
with indices read cyclically. On any interval of $s<L$ vertices
their number $p$ is less than $sT/L+1$, so
\[
 cp-(a-c)s<c+sg/L<c+g.
\]
The left side is a multiple of $g$ and hence at most $c$.

The full cost is $c(L+T)-aL=g$. A proper selection touching
every cycle vertex saves at least $c$ and hence costs at most zero.
Otherwise split the touched vertices into maximal consecutive runs.
On a run of length $s$ at most $s-1$ cycle edges and $p$ pendants
were chosen, giving cost at most $c(s-1+p)-as\le0$.
For strictness, if $r=2$ then $c<a$ and at most one pendant
is used. The selected cycle edges and this possible pendant number
at most the touched vertices, except for the whole cycle with one
pendant. Choose $L$ so that $(a-c)L>c$ when $c<a$; this also
settles that exception. If $r\ge3$, at most one edge is possible
and it must be a cycle edge, with two internal cycle vertices.
Its cost is negative. Restore the private internal vertices on
each edge to finish.
\end{proof}

\begin{theorem}[Infinite degree at every nonempty object]\label{thm:every}
For $b<(k-1)a$ each nonempty $P$ in $\mathcal C(k,a,b)$ has
infinite small Ramsey degree.
\end{theorem}

For propagation of infinite degree along embeddings by repeated
amalgamation, compare \citet[Lemma~5.6, p.~20]{Parity}. Here a closed
copy need not contain any closed point. We therefore work
with entire copies as terminals. Charging edge slots rather than
whole edges makes it possible to force a directed path from some
child copy to its parent. The bounded forward balls then give one
finite palette independently of the ambient structure.

\begin{proof}
Replace each terminal of the connector by a disjoint copy of $P$,
using a fixed designated vertex of that copy at the attachment.
Give the union any order extending the separate orders.
For any induced subset the predimension is the sum of its
predimensions inside the copies, minus $w(J)$ for the connector
edges it contains, plus $a$ for each selected internal vertex
not incident to $J$. Every nonempty intersection with a copy
contributes at least $g$.
 If all edges occur, all the copies are met,
so even after subtracting the contribution of one whole copy the
remainder is positive. For a proper edge set the same follows as
soon as two copies are met. With at most one copy met, any nonempty
selection of edges has strictly negative cost; with none of the
edges, each extra internal vertex gives a strict gain. This proves
positivity and strict closedness of every terminal copy.

We use the orientation method of
\citet[Theorems~3.8 and 3.16, pp.~20--21, 23]{EvansHubickaNesetril2019}, with one
slot for each unit of the edge cost. On any finite target distribute $b$ slots of each hyperedge among
its incident vertices, using at most $a$ slots at each vertex.
Hall's condition \citep[Theorem~1, p.~27]{Hall} follows from positivity on the union of any
family of edges. Draw arcs from a vertex paying a slot to all
other vertices of that edge. Each vertex has at most $a(k-1)$
out-neighbours.

Designate one terminal as parent. If it pays no connector slot,
then some other terminal reaches it by a directed path using the
connector. Suppose to the contrary that no other terminal reaches it. Take the vertices $S$ that can reach the parent
(including itself) using these edges. Among terminals $S$ contains
only the parent. All slots of edges meeting $S$ are paid inside
$S$, by the direction rule. Let $J$ be the edges disjoint from
$S$. This is a proper selection since the parent is incident to
an edge. Writing $U$ for all internal vertices, we get
\[
 b|E\setminus J|
 =g+a|U|-b|J|
 \ge g+a|U\cap S|,
\]
because $w(J)\le0$. This exceeds the available internal capacity
and proves the assertion. A simple path so obtained has length
at most the number $l$ of vertices of the connector.

For any $t\ge1$ build a rooted tree of copies of $P$ to depth $t$.
At each nonleaf attach $a+1$ fresh connectors with terminal copies,
identifying their parent copies with that vertex of the tree.
The other copies are its children. All gluings are ordered free
amalgams over closed copies. In any embedding of this finite object
one connector at each nonleaf has no slot paid by the designated
parent vertex. Following a child as above at every step gives
$t+1$ distinct designated vertices with successive paths directed
towards the root, of length at most $l$ each.

In the target link two distinct vertices by an undirected edge if
one reaches the other in at most $tl$ steps. Each vertex reaches at
most $B=\sum_{i=0}^{tl}(a(k-1))^i$ vertices. Every induced subgraph
on $v$ vertices therefore has at most $Bv$ edges, hence admits a
vertex of degree at most $2B$ if nonempty. Greedy coloring in reverse deletion order gives a proper coloring in $2B+1$ colors. Color a copy
of $P$ by its designated vertex. The $t+1$ vertices above form a
clique, so every copy of the tree sees at least $t+1$ colors.
\end{proof}

\section{Amalgamation and the limit group}\label{sec:group}

The alternating bridge argument below reduces totality to a
calculation on finite closed supports. First construct the limit.
There are countably many isomorphism types. In the strong Fra\"iss\'e
construction \citep[Theorem~2.6, p.~8]{EvansHubickaNesetril2019}, form a
chain of finite closed extensions, enumerating every extension request
over a closed subset of every stage and meeting it later by free
amalgamation. Every finite subset of the union $M$ belongs to a closed
stage. Here $B\leq_\delta M$ for finite $B$ means that $B$ is closed
in every finite superset in $M$. The chain gives the extension property
over every such $B$ by restriction and transitivity. Alternately
extending isomorphisms of closed sets in the two directions, with
each next point included in a finite closed enlargement, gives
homogeneity. The family of all finite closed supports, including the
empty set, is invariant and cofinal. Its nonempty members with
restrictions of automorphisms as arrows give precisely the closed
embeddings, up to equivalence: closed images admit extension of their
isomorphisms by homogeneity.

\begin{lemma}[Ordered alternating bridges]\label{lem:bridge}
Let $B,C\leq_\delta D$, put $F=B\cap C$, and let
$d_0,d_1:D\to E$ be closed increasing embeddings agreeing on
$F$. For all sufficiently large even $s$, there is a positive
ordered hypergraph $Z$ containing $E$ as a closed substructure,
and closed increasing embeddings $a_0,\ldots,a_s:D\to Z$,
such that $a_0=d_0$, $a_s=d_1$ after inclusion of $E$, and
successive maps agree alternately on $B$ and $C$.
\end{lemma}
\par
The ordered bridge of \citet[Lemma~3.3]{TotalCategories} interpolates
the two embeddings. The additional point is to make the gain
from strict closedness on a long chain exceed the possible loss
when the ends are joined.
\begin{proof}
Use the ordered set construction of
\citet[Lemma~3.3, pp.~8--10]{TotalCategories}. For completeness, its
pieces are one copy of $E$ and $s-1$ copies of $D$ in a circle, linked
by identifying successive copies alternately over $B$ and $C$; use
$d_0,d_1$ at the two ends. For every sufficiently large even $s$
they can be ordered compatibly. A point of $F$ is common to every
piece; any other point lies in at most three consecutive pieces, with
a third occurrence possible only through the $E$-piece. Deleting one
link boundary gives a chain in which each point occurs on one interval.
Reclosing identifies at most $m=\max(|B|,|C|)$ pairs, none from $F$.
If $D$ is empty the assertion follows at once by taking $Z=E$.

Give the circle exactly the edges of its pieces. The argument
of \citet[Lemma~4.7, pp.~13--14]{TotalCategories} works for all
arities: if an edge of one piece has all its vertices in another
piece, either it lies in $F$, or its vertices share the short path
between those pieces. Indeed nonconsecutive pieces sharing a point
off $F$ must be the two neighbors of $E$, and all their shared
vertices then belong to $E$. Consecutive pieces agree on the
induced structure of their prescribed overlap. Thus the edge is
present all along the path and every piece is induced.

After cutting between two pieces, one obtains a linear free amalgam
$L$ over the consecutive overlaps: a new piece meets the union of
its predecessors exactly in its overlap with the immediately preceding
piece, by the interval property. Every piece is closed there by
Lemma~\ref{lem:closure}. For $q:L\to Z$ and
$\widetilde U=q^{-1}(U)$ there are at most $m$ lost vertices, and
every edge induced on $U$ is the image of an edge on $\widetilde U$.
Consequently
\[
 \delta_Z(U)\ge\delta_L(\widetilde U)-am .
\]
If some piece meets $U$ only on $F$, cut next to that piece.
Then $\widetilde U$ projects bijectively, with exactly the same edges,
so positivity for nonempty $U$ and strict increase over each properly
contained piece follow from the linear amalgam.

Otherwise every piece meets $U$ off $F$. Mark each stage in the
cut chain where a point off $F$ of $\widetilde U$ first appears.
Points starting together cover at most three successive stages,
so at least $\lceil s/3\rceil$ stages are marked. Upon attachment
the increment of $\delta$ on the induced set is its contribution
in the new piece minus its contribution in the overlap. Restriction
of strict closedness makes this nonnegative, and at least one at a
marked stage by integrality. The initial stage obeys the same rule
by positivity. Choose the even length so large that
\[
 \delta_Z(U)\geq\lceil s/3\rceil-am>\delta(E)\geq\delta(D).
\]
Thus every piece is closed and all nonempty induced sets are positive.
The end copies of $D$ are closed as well by transitivity.
\end{proof}

\begin{theorem}[Totality for every parameter]\label{thm:total}
For every $k,a,b$ under consideration, $\mathcal C(k,a,b)$
is total. In its homogeneous limit,
\[
 \langle G_B,G_C\rangle=G_{B\cap C}
\]
for finite closed $B,C$, and every open subgroup is the
pointwise stabilizer of a finite closed subset, possibly empty.
\end{theorem}
The bridge will give generation of stabilizers as abstract groups.
With this equality, a smallest support identifies each open subgroup,
and the remaining action hypotheses follow from the functorial
amalgams.
\begin{proof}
For $g\in G_{B\cap C}$, choose a finite closed $D$ containing
$B\cup C$ and a finite closed $E$ containing $D\cup gD$.
Apply Lemma~\ref{lem:bridge} to the identity
and $g|_D$. Embed the bridge into the limit over $E$, and
extend its copies of $D$ to automorphisms $g_i$, with
$g_0=1$, $g_s=g$. The elements $g_i^{-1}g_{i+1}$ fix
alternately $B$ and $C$, and their product is $g$. The reverse
inclusion is immediate, proving the displayed identity.

For an open $U$, choose a finite closed $B$ of least size
with $G_B\leq U$. For $u\in U$, both $G_B$ and $G_{uB}$
lie in $U$, so $G_{B\cap uB}\leq U$. Minimality and
intersection closure imply $uB=B$. Its finite order makes
$u|_B$ the identity. Thus $U=G_B$; this includes the empty
support when $U=G$.

Free amalgamation gives infinitely many copies over $B$ of
any finite closed extension containing a point outside $B$.
Homogeneity therefore makes every $G_B$-orbit outside $B$
infinite, and $\operatorname{Fix}(G_B)=B$.
For any nonempty full cosieve of the undercategory at $P$,
fix an object $P\to Z$ in it. The functorial amalgams of the
variable object with $Z$ stay in the cosieve and receive natural
arrows from the identity and the constant object $P\to Z$.
These transformations contract its nerve; the analogous construction
over the empty base contracts the entire indexing nerve. The four
hypotheses (K1)--(K4) of \citet[Proposition~3.2, pp.~7--8]{TotalCategories}
are now verified: cofinal invariant supports, exact fixed-point
sets, the open subgroup assertion, and contraction of nonempty
cosieves under every object. By that result, which uses Quillen's
Theorem~A \citep[\S1, pp.~93--96]{Quillen}, every component of any category of
elements is weakly contractible or equivalent in homotopy to the
indexing nerve. Thus each is weakly contractible.
\end{proof}

\section{Failure of exactness and amenability}\label{sec:failure}

Below the threshold, a sparse finite object with only singleton
proper closed parts forces a private vertex among any finite family
of its copies. This detects arbitrary signed coefficients. For
amenability one can instead count orientations incident to one
vertex, without a claim about sparsity of the shadow.

\begin{lemma}[Sparse atoms]\label{lem:atom}
If $b<(k-1)a$, there is a positive ordered hypergraph $W$
on $n\geq3$ vertices such that, with $d=\delta(W)$,
\[
 a<d\leq an/2,\qquad
 \delta(U)\geq d\quad(2\leq|U|<n).
\]
Its only proper nonempty closed subsets are singletons.
\end{lemma}
The purpose of the upper bound $d\le an/2$ is to force a private
vertex in every finite nonempty family of closed copies. Cycles handle
one graph range, nearly complete vertex sets handle two other
ranges, and a common core reduces the remaining cost of an edge.
Four constructions cover the parameter range.
\begin{proof}
If $k=2$ and $a/2\leq b<a$, put $h=a-b$ and
$n=\lfloor a/h\rfloor+1$, and take the $n$-cycle. Then
$d=nh\in(a,a+h]$ and $h\leq a/2$. Every proper induced
subgraph on $s\geq2$ vertices is a forest, so its predimension
is at least $as-b(s-1)=hs+b\geq a+h\geq d$.

If $k\geq3$ and $b\leq a$, set
$f(s)=as-b\binom{s}{k}$ and choose the least $n\geq4$
with $f(n)\leq2a$. Such an $n$ exists. The consecutive
differences of $f$ are nonincreasing, $f(2)=2a$ and
$f(3)\geq2a$, so $f(s)\geq2a$ for $2\leq s<n$.
Choose any $e=\lceil(an-2a)/b\rceil$ distinct $k$-edges.
There are enough edges because $f(n)\leq2a$. Now
$2a-b<d=an-be\leq2a$, hence $d>a$, and every proper
$s$-point subset has predimension at least $f(s)\geq d$.
Since $n\geq4$, also $d\leq an/2$.

If $k=2$ and $b<a/2$, use the same construction with
$L=2a-b$ in place of $2a$. Here $f(2)=L$ and $f(3)>L$;
take the least $n\geq4$ with $f(n)\leq L$ and
$e=\lceil(an-L)/b\rceil$. Then
$a<2a-2b<d\leq L<2a\leq an/2$, and the same proper-subset
estimate applies.

In the remaining case $b>a$, put
\[
 q=\lceil b/a\rceil-1,\quad h=b-qa,\quad c=k-q,
 \qquad r=\left\lfloor\frac{(c-1)a-1}{h}\right\rfloor.
\]
One has $q\geq1$, $0<h\leq a$, $c\geq2$ and $r\geq1$.
Take a core of $c$ vertices and $r$ disjoint petals of $q$
vertices, with one edge for the core together with each petal.
Then $n=c+rq$ and $d=ac-rh\in(a,a+h]$.
A subset missing a core point has no edge and, if its size
is at least two, predimension at least $2a$. A proper subset
containing the core has $t<r$ full petals and $s\geq0$
other petal vertices, hence predimension $ac-th+as>d$.
If $n\geq4$, then $d\leq2a\leq an/2$. If $n=3$,
necessarily $c=2$, $q=r=1$; maximality of $r$ gives
$2h\geq a$ and $d=2a-h\leq3a/2$.

Give each constructed hypergraph any linear order. Every
proper extension of a singleton has predimension greater
than $a$, so singletons are closed. A proper subset with
at least two points has $W$ as an extension of no greater
predimension, and is not closed.
\end{proof}

\begin{theorem}[Failure of exactness over every nonzero ring]\label{thm:fail}
Write $A=\mathcal C(k,a,b)$ and let $V$ be a singleton.
Suppose $b<(k-1)a$ and let $W$ be as in
Lemma~\ref{lem:atom}. For its singleton
maps $v_1,\ldots,v_n:V\to W$, and any nonzero unital ring
$R$, the natural map
\[
 D_W:R[A(W,-)]\longrightarrow R[A(V,-)]^{n-1},\qquad
 [g]\longmapsto([gv_i]-[gv_1])_{i=2}^n
\]
is objectwise injective, while its map on colimits is zero.
Its cokernel $Q_R$ satisfies $L_1\colim_A Q_R\cong R$.
\end{theorem}
\begin{proof}
We use the private-vertex argument of
\citet[Theorem~4.11]{TotalCategories} with the preceding atom.
Two distinct closed copies of $W$ in a target intersect in
a proper closed subset of either copy, by restriction of
closedness. Their intersection therefore has at most one
vertex. Different arrows have different images because
$W$ is ordered. Their original $k$-edge sets are disjoint.
For $r$ distinct copies with union containing $v$ vertices,
positivity of the induced union gives
\[
 av>br|E(W)|=r(an-d)\geq anr/2.
\]
If every vertex belonged to at least two copies, incidence
counting would give $nr\geq2v$, a contradiction. Thus
one vertex is private to a single copy.

Apply this to the nonzero support of a vector in $R[A(W,X)]$.
At a private vertex, one component of its image under $D_W$
has exactly that copy's coefficient or its negative. This
is nonzero, proving injectivity without a commutativity
assumption on $R$.

Each free covariant representable is projective and has
colimit $R$. On colimits each singleton inclusion induces
the identity, so $\colim D_W=0:R\to R^{n-1}$.
The resulting length-one projective resolution of $Q_R$
gives $L_1\colim Q_R=\ker(0)=R$. In particular no
affine equalizer of the singleton family can exist.
\end{proof}

\begin{proposition}[A quantitative gap]\label{prop:gap}
For the same atom $W$ and any finite probability $(t_g)$ on closed
copies of $W$ in one target, let $\mu_i$ be the image measure
at vertex $i$. Then
\[
 \sum_{i=2}^n\|\mu_i-\mu_1\|_1>2(n-d/a-1)\ge n-2 .
\]
\end{proposition}
\begin{proof}
Let $w(v)=\max_{g:\,v\in gW}t_g$, taking zero for an empty maximum.
For $s\ge0$ with at least one copy of weight greater than $s$,
the union calculation above gives
\[
 \left|\bigcup_{t_g>s}gW\right|>(n-d/a)\,|\{g:t_g>s\}|.
\]
Integrate in $s$: strictness holds on an interval of positive length,
so $\sum_v w(v)>n-d/a$. But $w(v)\le\max_i\mu_i(v)$ is bounded by
$\mu_1(v)+\sum_{i>1}(\mu_i(v)-\mu_1(v))_+$. Each difference has mass
zero. Summing gives the first inequality, and $d\le an/2$ gives the
second.
\end{proof}

\subsection{Nonamenability and co-precompact subgroups}

\begin{proposition}[Nonamenability below the threshold]\label{prop:nonam}
If $b<(k-1)a$, the homogeneous automorphism group is
not amenable, both with and without the independent order.
\end{proposition}
We assign individual hyperedges, without assuming that the graph of
pairs lying in hyperedges is sparse. This extends the orientation
argument of \citet[\S3.1 and Theorem~3.8, pp.~18--21]{EvansHubickaNesetril2019};
the expectation argument there is credited to Todor Tsankov.
\begin{proof}
Set $h=\lceil a/b\rceil$. Consider the space of assignments
of each hyperedge to one of its vertices such that no
vertex receives more than $h$ edges. It is a closed
subspace of the compact product $\prod_e e$. It is
nonempty: for a finite set $J$ of edges with union $U$,
positivity gives $|J|<(a/b)|U|\leq h|U|$. Hall's theorem \citep[Theorem~1]{Hall}
matches those edges to $h$ copies of the vertices, and
compactness passes to all edges. The automorphism action
is continuous, since each coordinate has open stabilizer.

The single-edge structure has all its singletons closed,
because $ka-b>a$. Fix a closed edge $e$ in the limit.
Under an invariant probability measure, some event
that $e$ is assigned to $x\in e$ has probability $p>0$.
Free amalgamation of arbitrarily many copies of the
single edge over $x$, followed by homogeneity, gives
infinitely many distinct edges in its $G_x$-orbit.
For any $N$ of them, the expected number assigned to
$x$ is $Np$, but the defining bound makes it at most
$h$. This contradiction proves nonamenability.
\end{proof}

\begin{corollary}\label{cor:noexp}
When $b<(k-1)a$, the group $G=G(k,a,b)$ has no co-precompact
extremely amenable subgroup.
\end{corollary}
\begin{proof}
If $H$ were such a subgroup, its orbits on the embeddings of a
fixed nonempty $P$ into the limit would be finite in number:
$H\backslash G/G_P$ is finite by co-precompactness and inversion.
Choose $t$ greater than that number and use the finite witness
and palette of Theorem~\ref{thm:every}. In the compact space of
all colorings of the copies of $P$, require every copy of the
witness to see at least $t$ colors. These are closed conditions,
finitely satisfiable in one finite closed substructure. They give
a nonempty compact $G$-space (the stabilizer of each copy is open).
An $H$-fixed point could use no more colors than the number
of orbits, a contradiction.
\end{proof}

\subsection{An unordered ternary obstruction}
\label{sec:unordered-frucht}

Let $\mathcal U$ be the category of finite nonempty simple ternary
hypergraphs with $\delta(S)=2|S|-3|E(S)|>0$ for every nonempty
vertex set $S$, where $E(S)$ consists of the edges contained in $S$.
An arrow is an induced embedding with closed image. Here $A$ is closed
in $T$ if $\delta(B)>\delta(A)$ whenever $A\subsetneq B\subseteq T$.
There is no order on the vertices. On a single edge the average of
its six permutations has rational mass one and identical restrictions
along the three singleton inclusions. To obtain an obstruction after
forgetting the order we use a rigid hypergraph.

\begin{proposition}\label{prop:unordered-frucht}
There are eighteen singleton maps into one object of $\mathcal U$
such that, for every nonzero unital ring $R$, their difference map
has a cokernel $Q_R$ with $L_1\operatorname{colim}_{\mathcal U}Q_R
\cong R$ as left $R$-modules. In particular these colimits are not exact.
\end{proposition}

\begin{proof}
Let $J$ be the cubic graph of
\citet[Figure~1 and Theorem~2.3, p.~368]{Frucht1949}, whose
automorphism group is trivial.
One description is the cycle on $\mathbb Z/12$ with the matching
\[
 \{0,7\},\quad \{1,11\},\quad \{2,10\},\quad
 \{3,5\},\quad \{4,9\},\quad \{6,8\}.
\]
Every nontrivial edge cut has size at least three. Indeed, a cut
crossing just two cycle edges bounds a cyclic interval, of length
at most six after taking its complement if necessary. For lengths
$1,\ldots,6$, counting matching pairs with exactly one endpoint
in each of the twelve intervals gives respective minima
$1,2,1,2,1,2$.

The vertices of $W$ are the eighteen edges of $J$. Its eleven
hyperedges are the incident triples at the vertices of $J$ other
than $0$. The triples recover these eleven graph vertices. Each
token of degree two joins its two triples and each token of degree
one joins its triple to the missing vertex. Thus every automorphism
of $W$ induces an automorphism of $J$. Fixing all graph vertices
also fixes their edges. Hence $W$ is rigid.

We have $\delta(W)=3$. For $U\subseteq W$, let $S$ index the
triples contained in $U$. If $S$ is nonempty, their union has
$3|S|-|E_J(S)|$ tokens and contains exactly these triples. Its
predimension is $3|S|-2|E_J(S)|=|\partial_J S|\geq3$, since
$0\notin S$. Each remaining token adds two. If $U$ contains no
triple, its predimension is $2|U|$. Hence the only proper
nonempty closed subsets of $W$ are its singletons.

Closedness restricts to induced substructures, since submodularity gives
$\delta(C)-\delta(A\cap V)\geq\delta(C\cup A)-\delta(A)>0$ for
$A$ closed and $A\cap V\subsetneq C\subseteq V$. Distinct
embeddings of $W$ in a target therefore have distinct images
meeting in at most one vertex. A nonempty family of $s$ such
images contributes $11s$ distinct triples to its union $Y$.
Positivity gives $2|Y|>33s$. If every vertex were shared, counting
the $18s$ incidences would instead give $2|Y|\leq18s$.

Let $P$ be a singleton, enumerate its maps $u_1,\ldots,u_{18}$
to $W$, and write $D_A=R[\mathcal U(A,-)]$. Apply the
private-vertex argument of \citet[Theorem~4.11, p.~15]{TotalCategories}
to the difference map
\[
 D_W\longrightarrow D_P^{\oplus17},\qquad
 [g]\longmapsto\bigl([gu_i]-[gu_1]\bigr)_{i=2}^{18}.
\]
For any nonzero vector, the preceding count supplies a vertex in
just one image in its support. In one component its coefficient is
that image's coefficient or its negative. Thus the map is
objectwise injective. The $D_A$ are projective by evaluation and
each has colimit $R$, generated by its identity arrow. Each
difference becomes zero on colimits, so the resulting projective
resolution of the cokernel gives the stated first derived colimit.
\end{proof}

\section{The Ramsey range, including equality}

Components become indivisible at equality. A position set for
each entire component, rather than a bound on its size, lets
ordinary Ramsey theory handle their interleavings.

\begin{theorem}[The threshold and its equality case]\label{thm:high}
If $b\geq(k-1)a$, the category $\mathcal C(k,a,b)$ is
Ramsey and exact over every ring, and its homogeneous
automorphism group is extremely amenable. If $b\geq ka$,
it is exactly the category of nonempty finite orders
and increasing injections.
\end{theorem}
\begin{proof}
As indicated above, we first show that a closed copy must
contain the entire component of every vertex it contains.
Assume first $(k-1)a\leq b<ka$ and put
$\eta=b-(k-1)a\geq0$. A Berge cycle of $t$ edges has
a union of at most $(k-1)t$ vertices and therefore
predimension at most $-\eta t\leq0$. Positivity excludes
such cycles, including a two-edge cycle. The incidence
graph is consequently a forest. A connected component
with $r$ edges has $1+(k-1)r$ vertices and predimension
$a-r\eta>0$. Conversely, unions of hypertrees satisfying
these inequalities are positive, since every induced
component has at most the number of edges of its original
component.

A closed subset contains every edge it meets: if it
contains $j\geq1$ but fewer than $k$ vertices of an edge,
adjoining the missing vertices changes predimension by
at most $a(k-j)-b\leq a(1-j)\leq0$. It must therefore
contain each component it meets. Conversely a union of
components is closed, since a proper extension adds a
nonempty positive subset of other components.

At equality $\eta=0$ arbitrarily large finite hypertrees are allowed.
The result also follows from \citet[Theorem~1.3, p.~4]{EvansHubickaNesetril2021}
by adding the unary set-valued function taking a vertex to its entire
component. The substructures are precisely component unions, the
class with that function is a free-amalgamation class, and the
powerset convention permits unbounded finite values. Here is a direct
proof that avoids any bound on the component sizes.

Given ordered objects $P,Q$ with an embedding $P\to Q$ and a finite
palette, choose $N$ by the finite Ramsey theorem \citep[Theorem~B, pp.~267--269]{Ramsey} for
$|P|$-sets and homogeneous $|Q|$-sets. For each ordered component
type $T$ in $P$ or $Q$, and each $|T|$-set of positions $J$ in
$\{1,\ldots,N\}$, make one disjoint copy $T_J$ with its vertices
assigned to $J$ in increasing order. Take the disjoint union of all
these copies and order by position, breaking ties arbitrarily.
It is positive, and every copy retains its order. Each $|P|$-set
of positions gives a canonical closed embedding of $P$, by assigning
the positions in order and taking the indicated copy of each
component on its assigned positions. Color position sets by these
embeddings. A homogeneous $|Q|$-set gives a canonical copy of $Q$
the same way. Every closed $P$-copy therein is the canonical one
on its positions: each component maps onto an entire component
and the increasing isomorphism is unique. This gives the Ramsey
property. When $P$ does not embed in $Q$ the assertion is vacuous
with target $Q$.

The integral Ramsey equalizer lemma
\citep[Lemma~4.1, pp.~6--7]{Binary} applies since all Hom sets
are finite. There is a commuting square on every common-source span by free
amalgamation (Lemma~\ref{lem:closure}). Thus the criterion of Isbell and Mitchell
\citep{IM}, as stated in \citet[A.3, Theorem~{[4]}(iii), pp.~369--370]{AKR}, gives integral exactness; forgetting
scalars gives exactness over any unital ring.
The strong-class Ramsey/extreme-amenability correspondence
of Kechris, Pestov and Todorcevic, in the form for strong maps
given by \citet[Theorem~2.13, p.~13]{EvansHubickaNesetril2019}
following \citet[Theorem~4.8]{KechrisPestovTodorcevic} and
\citet[Theorem~1]{NVT}, applies to
this rigid class, giving extreme amenability.

Finally, if $b\geq ka$, a single edge already has
nonpositive predimension. Every object is edgeless,
every subset is closed, and the category is the stated
finite-order category. The finite Ramsey theorem and
the same consequences apply.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:main}]
Theorem~\ref{thm:total} gives totality.
Below the threshold, Theorems~\ref{thm:fail}
and~\ref{thm:every}, Corollary~\ref{cor:noexp} and
Proposition~\ref{prop:nonam}
give all failures. Above and at the threshold
Theorem~\ref{thm:high} gives all positive assertions,
since extreme amenability implies amenability. The category is never
filtered: two different singleton inclusions into an edgeless pair
are closed, and postcomposition by an embedding never equalizes them.
\end{proof}

\section{Which shadows are sparse?}\label{sec:shadow}

The issue is the cost of an edge whose other vertices are outside
the set being counted. Charge only its cost after subtracting the
maximum contribution from those external vertices.

\begin{proposition}[The shadow graph]\label{prop:shadow}
The graph joining two vertices when they lie in a common hyperedge
has a uniform linear sparsity bound on the class $\mathcal C(k,a,b)$
if and only if $b>a(k-2)$. For $\mathcal C(3,2,3)$ every \emph{nonempty} finite
vertex set $B$ spans fewer than $2|B|$ shadow edges.
\end{proposition}
\begin{proof}
The empty set satisfies the nonstrict linear bound. For the strict
estimates take $B\ne\varnothing$ and write $e=|E(B)|$. Choose distinct external hyperedges covering
all shadow pairs not covered by an internal hyperedge; let their
number be $t$. Each adds at most $k-2$ vertices. Positivity on
their union with $B$ gives
\[
 [b-a(k-2)]t<a|B|-be.
\]
If the bracket is positive, both $e$ and $t$ have linear bounds
in $|B|$, and at most $\binom{k}{2}(e+t)$ pairs are covered.
For $k=3,a=2,b=3$, each external witness contains exactly two
vertices of $B$ and accounts for one additional pair. Thus
$3(e+t)<2(|B|+t)$ and $3e+t<2|B|$.

Conversely, for each pair in an arbitrarily large set $B$, add
$k-2$ private vertices and the hyperedge consisting of the pair
and those vertices. A subset containing $r$ complete edges has
predimension at least
\[
 a|U\cap B|+[a(k-2)-b]r.
\]
This is positive when $r>0$ and $b\leq a(k-2)$; an edgeless
nonempty subset is positive as well. The induced shadow on $B$
is complete, excluding a uniform linear bound.
\end{proof}

\begin{remark}[A sparsity assertion for relations]\label{rem:shadow}
The passage from an arbitrary sparse relation to its shadow graph
in \citet[Remark~3.2, p.~18]{EvansHubickaNesetril2019} needs an additional
hypothesis. To see the failure of its stated bound, take eight
vertices and one new vertex $z_{ij}$ for each of their $28$ pairs.
Use the ordered relational tuples $(i,j,z_{ij})$, $i<j$.
Every induced subset contains at most as many tuples as vertices,
because each tuple has its own private vertex. Its shadow on the
original eight vertices nevertheless has $28$ edges, exceeding
the proposed bound $\binom{3}{2}\cdot8=24$.
Proposition~\ref{prop:shadow} proves the needed bound in the
predimension case directly.
\end{remark}

\section{Oligomorphic examples at every parameter below the threshold}
\label{sec:cap}

Fix $b<(k-1)a$ and an atom $W$ as in Lemma~\ref{lem:atom}.
Let $n=|W|$ and $d=\delta(W)$. In the spirit of
\citet[Definition~4.13, Theorem~4.14 and Example~4.15,
pp.~26--27]{EvansHubickaNesetril2019}, impose a further bound
on every induced substructure. We only need a discrete growth
condition. Let $F:\mathbb N_0\to[0,\infty)$ be nondecreasing
and unbounded, with
\begin{equation}\label{eq:cap}
 F(0)=0,\quad F(1)\le a,\quad F(n)\le d,\qquad
 F(x+y)\le F(x)+y/x\quad(x\ge1,\ y\ge0).
\end{equation}
Let $A_F$ be the full subcategory of $\mathcal C(k,a,b)$ on
objects satisfying $\delta(U)\ge F(|U|)$ for every subset $U$.
In particular strict positivity for nonempty $U$ is still required.

\begin{theorem}\label{thm:cap}
The class defining $A_F$ has functorial free amalgamation over
closed bases and its ordered homogeneous limit group is oligomorphic
and nonamenable. The category is total and fails exactness over
every nonzero unital ring, with the same witness and marginal gap
as in Theorem~\ref{thm:fail} and Proposition~\ref{prop:gap}.
Every object having a closed singleton has infinite Ramsey degree.
If $F(2)>a$ this holds for every object.
\end{theorem}

A restriction of the class need not preserve totality. The issue
is whether the cyclic bridges can still be made. The integral
gain along the bridge grows linearly, whereas \eqref{eq:cap} forces
at most logarithmic growth. The finite obstruction needs a
different check: the restriction has to keep the entire atom.

\begin{proof}
In a free amalgam over $A$, each subset is the free amalgam
of its intersections with the two sides over its intersection
with $A$, with closed base by restriction. Thus it is enough
to check an amalgam $B_1\cup_A B_2$ with both extensions proper
and $|B_1|\ge|B_2|$. By the estimate of
\citet[Example~4.15]{EvansHubickaNesetril2019}, here in discrete
form, the gain $\delta(B_2)-\delta(A)$ is at least one and
\[
 \delta(B_1\cup_A B_2)\ge F(|B_1|)+1
 \ge F(|B_1|+|B_2\setminus A|).
\]
The same gap order gives functoriality. For a finite $P$ in the
limit take an inclusion-maximal predimension minimizer among the
extensions of $P$ in a finite closed ambient set. It is closed;
intersection with any other closed superset of $P$ cannot be
proper in it, by restriction of strict closedness and minimality
of the value. Thus this is the least closed superset and is
independent of the ambient closed stage. In particular
\[
 F(|\operatorname{cl}P|)\le\delta(\operatorname{cl}P)
          \le\delta(P)\le a|P|.
\]
There are only finitely many possibilities for the resulting
bounded-size ordered structure with a marked tuple of given length.
Homogeneity gives oligomorphicity.

Summing the unit increments in \eqref{eq:cap} gives
$F(l)\le F(1)+\sum_{i=1}^{l-1}1/i$ for $l\ge1$. In the notation
of Lemma~\ref{lem:bridge} choose the even length large enough that
\[
 \lceil s/3\rceil-am>
 \max\{\delta(E), F((s-1)|D|+|E|)\}.
\]
When a piece is missed away from the common intersection, the
subset lifts unchanged into the linear free amalgam, where the
bound holds. Otherwise the marked stages prove the displayed
lower bound on predimension, and the argument of $F$ bounds
the entire size. The bridge is thus in the restricted class.
The proof of Theorem~\ref{thm:total} now applies unchanged,
including the fixed sets and open stabilizers.

The singleton bound and $F(n)\le d$ preserve $W$ by the
proper-subset estimate of Lemma~\ref{lem:atom}. All free
representable and probability arguments in Section~\ref{sec:failure}
therefore apply. In particular the class contains a single edge
with closed singletons, so the same expectation argument gives
nonamenability.

To see the degree assertion, freely attach $a+1$ child edges at
each nonleaf of a rooted loose tree of depth $t$, taking all other
vertices of each new edge fresh. This is allowed by closedness
of a singleton in a single edge. At every tree vertex attach a
copy of the chosen object along its designated closed singleton.
With the slot assignment of Theorem~\ref{thm:every}, some child
edge has no slot paid by the parent, hence a child paying a slot.
The resulting directed path towards the root gives $t+1$ colors
by the same reachability coloring with path bound $t$.
If $F(2)>a$, all proper extensions of a singleton have
predimension greater than $a$, as required.
\end{proof}

For each triple below the threshold one can take $F(0)=0$ and
\[
 F(x)=a+\lambda\log x\quad (x\ge1),\qquad
 0<\lambda\le\min\{1,(d-a)/\log n\}.
\]
The growth condition follows from $\log(1+y/x)\le y/x$.
For $(k,a,b)=(2,2,1)$ the atom may be a triangle with $n=d=3$.
Another choice is $F(x)=\log(1+5x)$, since
$\log6<2<\log11$ and $\log16<3$. It gives
$|\operatorname{cl}P|\le(e^{2|P|}-1)/5$.

\section{Infinite degree without a closed singleton}

\begin{theorem}\label{thm:cap-all}
Under \eqref{eq:cap}, every object of $A_F$ has infinite small
Ramsey degree.
\end{theorem}

The issue is a copy whose small predimension does not pay for
many new vertices. We attach a smallest closed part of it to
each terminal. In the difficult case the edges between the
terminals have only two vertices left after the private vertices
are removed. We subdivide these edges until their effective
cost is small: then even a short piece of the cycle must touch
many terminal copies or have a large surplus. Either pays for
the logarithmic growth of the bound.

\begin{proof}
Choose a minimal nonempty closed substructure $A$ of the given
object $P$. If it is a singleton, use Theorem~\ref{thm:cap}.
Otherwise let $m=|A|$ and $d_0=\delta(A)$. Every nonempty
subset of $A$ has predimension at least $d_0$: a maximal
minimizer among its supersets is closed in $A$, hence equals
$A$. Thus
\[
  F(m)\le d_0\le a,\qquad m\ge k+1.
\]
Indeed, on at most $k$ vertices all singletons are closed, since
$ka-b>a$.

Use the tree proof of Theorem~\ref{thm:every} with copies of $A$,
attaching a copy of $P$ over each of them by free amalgamation.
Color a copy of $P$ at the designated vertex of its fixed
subcopy of $A$. The only new task is to construct one connector
whose union with the terminal copies of $A$ belongs to $A_F$,
and in which those copies are closed.
In the slot argument replace $g$ by $w(E)$; we need only $w(E)>0$ and $w(J)\le0$ for every
proper set of edges. Here $w$ counts only the connector, as in
Lemma~\ref{lem:connector}.

Write $h,c,r$ as in that lemma. For a nonempty selection of connector
edges, let $p$ count the terminals on them, $u=-w(J)$, and
$N$ count the incident internal vertices and $p$ entire terminal
copies. An induced subset giving this selection, restricted to
the incident vertices and the copies met at its terminals, has
size at most $N$ and predimension at least $pd_0+u$.
Extra copies and isolated internal vertices cause no problem,
by disjoint amalgamation. It suffices to check connected
selections, since each terminal has only one incident edge.
For $p>0$ it suffices that
\begin{equation}\label{eq:cap-charge}
 F(N)-F(m)\le(p-1)d_0+u .
\end{equation}
Moreover a positive right side ensures strict gain over any one
whole terminal copy that is included. We use
\begin{equation}\label{eq:cap-harmonic}
 F(N)-F(m)\le\sum_{i=m}^{N-1}\frac1i
 \le\log\frac{N-1/2}{m-1/2},
\end{equation}
by integrating $1/x$ over the intervals centered at the integers.

\smallskip
\noindent\emph{At least three residual vertices.}
For $r\ge3$ use Lemma~\ref{lem:connector} unchanged.
Each edge meets a fresh terminal and uses at most $k-1$
internal vertices, so $N\le pm+(k-1)p$.
For the full selection, $u=-\gcd(a,b)$ and $p$ tends to
infinity with the cycle length. Thus \eqref{eq:cap-charge}
holds with a positive right side for sufficiently long cycles.
For proper selections $u\ge0$. If $p\ge3$, then
\[
 \log\frac{N-1/2}{m-1/2}\le\log(2p)<p-1
\]
since $k-1\le m-2$. If $p=1$, then $u\ge1$ by the lemma and
$N<2m$. For $p=2$ the same logarithmic estimate with
$\log 4<2$ suffices unless $d_0=1$ and $u=0$.
In that exception two cycle edges cannot occur: they touch at
least three cycle vertices and cost at most $2a$ after the
private vertices are removed. Thus there is just one pendant,
$r=3$ and $c=a$. Since then $a$ divides $d_0$, we have
$a=1$, $b=k-2$. The object $A$ has at least two edges
(otherwise $d_0>1$), so $m\ge2(k-2)+1$. Now
\[
 N=2m+k-2\le 2m+(m-1)/2,
 \qquad (N-1/2)/(m-1/2)< 8/3 .
\]
Hence the logarithm is less than one, as required.
\smallskip
\noindent\emph{Two residual vertices.}
Now $h=k-2$ and $q=a-c>0$. Put
\[
 j=\lceil a/q\rceil-1,\qquad C=a-jq ,
 \qquad 0<C\le q,\qquad (j+1)C\le a .
\]
Use the balanced graph of Lemma~\ref{lem:connector} for
vertex cost $a$ and edge cost $C$, with a cycle as long as needed.
Replace each graph edge by a path of $j$ edges, adjoining
$k-2$ private vertices to each path edge. All new vertices are
internal. After paying for the private and subdivision vertices,
the cost of a whole path is
\[
 jb-a\bigl(j(k-2)+j-1\bigr)=a-jq=C.
\]
Thus a selection of whole paths has exactly its graph cost.
Begin with all selected whole paths and all actual intersections
with terminal copies, including those at the ends of broken paths.
Keep the selected original cycle vertices too. Isolated parts of
this initial selection are disjoint summands. An incomplete path contributes only loose path fragments, each
meeting the rest in at most one endpoint. Each added edge then
has at least $k-1$ new internal vertices, so its cost is negative.
Such fragments preserve the bound:
a loose path alone lies in the class, and if a singleton
at the attachment is not closed in the old part, one checks the
bound directly. Indeed a fragment of $v$ edges adds
$(k-1)v$ vertices at a gain of $qv\ge v$. For an old part of
size at least $k-1$ use \eqref{eq:cap}; a smaller nonempty
old part is edgeless, so attaching at one vertex gives a loose
path and isolated points. In this check old parts are the
actual induced subsets; a fragment disjoint from them is treated
separately. Thus one need only check selections of whole paths.

There is one adjustment when $j=1$ and $C=a/2$. To avoid two
pendants at the same vertex, take two disjoint long cycles of
equal length with one pendant per vertex, and join one vertex
of each cycle by a single further edge. Each cycle with all
its pendants has cost zero. A nonempty proper selection on
either side, counting also any endpoint of the joining edge,
has cost at most $-C$: on $s$ touched cycle vertices there
are at most $2s-1$ selected edges unless that entire side
is present. Thus the whole graph has cost $C>0$ and every
proper selection has cost at most zero.

Consider any connected selection of whole paths. Let $e$
be its number of graph edges and $s$ the number of cycle
vertices met. Thus $u=as-Ce$. If a cycle is present, then
$s$ is at least the chosen cycle length and $e\le s+1+p$.
The bound follows for long cycles, even if $p=0$. In detail,
\[
 pd_0+u\ge p+(a-C)s-C(p+1),\qquad
 pd_0+u\ge p-\gcd(a,C).
\]
The second inequality uses the full and proper costs.
If $p\ge s/2$ the second bound grows at least linearly
in $s$; otherwise use the first and $a\ge 2C$.
The size of the entire construction is linear in the cycle
length, so \eqref{eq:cap-harmonic} gives the bound and strict
gain over a terminal copy for all these selections at once.

Acyclic selections with no terminal are loose trees. For a
tree with $p\ge1$, we have $e=s+p-1$, $s\ge1$, hence
\[
 u=(a-C)s-C(p-1)\ge C(js-p+1),\qquad
 D=p-1+u\ge js,\quad
 je\le u+(j+1)(p-1).
\]
Here $u\ge0$ since the selection is proper, and $C\ge1$.
Counting vertices gives
\[
 N=pm+(k-1)je+1-p\le m(D+1)^2 .
\]
For $D\ge3$ this proves \eqref{eq:cap-charge}, since
$m\ge3$ and $\log(6/5)+2\log(D+1)<D$.
The small values are as follows.
\begin{itemize}
\item If $D=1$, then $j=s=1$. The case $p=2,u=0$
would require $C=a/2$ and two pendants at one vertex,
which the adjustment excludes. Thus $p=1$, $N<2m$,
and the bound follows from \eqref{eq:cap}.
\item If $D=2$, then $j\le2$ and $p\le3$. Unless
$j=2,p=3$, the bound on $je$ gives $je\le4$ and
$N\le3m+4(k-1)\le7m-8$, sufficient by
$\log 7<2$. In the remaining case $s=1$, $e=3$,
$u=0$. If $d_0\ge2$, the right side of
\eqref{eq:cap-charge} is at least four, sufficient since
$N\le9m$. Otherwise $d_0=1$ and $A$ has at least two
edges. As $j=2$ implies $b>(k-3/2)a$, we get
$m=(1+b|E(A)|)/a>2k-3$. Thus $N\le3m+6(k-1)\le6m$,
again sufficient by \eqref{eq:cap-harmonic}.
\end{itemize}
All gains over terminal copies are strict. The resulting
ordered connector therefore works in the restricted class,
which proves the theorem.
\end{proof}

\begin{remark}[Why one cycle may fail]\label{rem:two}
For $(k,a,b)=(3,2,3)$ let $F(0)=0$, $F(1)=\cdots=F(5)=1$,
and $F(t)=1+\sum_{i=5}^{t-1}1/i$ for $t>5$.
This satisfies \eqref{eq:cap} with the single edge as atom.
On five points take triples $012,034,134$. The whole structure
has predimension one; a proper nonempty subset has predimension
at least two (a four-set contains at most two triples).
Here $j=1$ and $C=1$. The one-cycle rule places $L+1$ pendants
on $L$ vertices. At a double pendant, two such five-point copies,
the common cycle vertex and two private vertices give thirteen
points and predimension $2$, whereas $F(13)=55991/27720>2$.
This is why the adjusted connector distributes the excess
between two cycles.
\end{remark}

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, wrote this paper. GPT-6.2 Astra (OpenAI), in Codex at reasoning effort ultra, revised the wording and Frucht attribution in Proposition~\ref{prop:unordered-frucht}. Gemini~4 Neon (Google) at extra high effort proofread the paper. No human has checked this paper. To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\begingroup\raggedright

\endgroup
\end{document}